\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools,booktabs,array}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{173955}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\cD}{\mathcal D}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Aut}{Aut}

\allowdisplaybreaks[2]
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\RH}{\operatorname{RHom}}

\newcommand{\kk}{\Bbbk}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\id}{\operatorname{id}}
\hypersetup{pdftitle={The Kuznetsov--Smirnov Conjecture for Coadjoint Varieties of Exceptional Type}}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\title[The Kuznetsov--Smirnov conjecture in exceptional types]{The Kuznetsov--Smirnov Conjecture for Coadjoint Varieties of Exceptional Type}
\author{Dongzhe Zheng}
\date{}
\begin{abstract}
We prove the Kuznetsov--Smirnov conjecture on residual categories of
coadjoint varieties in types $E_6,E_7,E_8$, completing the proof in
all Dynkin types. The new cases are $E_7$ and $E_8$. We construct
invariant rectangular Lefschetz collections of homogeneous bundles
and identify their right orthogonals with the derived categories of the
corresponding Dynkin quivers. The full collections on $E_7/P_1$ and
$E_8/P_8$ have lengths $126$ and $240$. For $E_6$, Boboc constructed
a Lefschetz collection, and a preprint of Goel announces a proof of the conjecture
for the rectangular block used here. We give an independent proof of
fullness. In type $E_8$ two Yoneda products determine a period of
the projected bundles. Twisting with the dual block proves generation,
and higher products on cycles of lengths three and five reduce the
number of generators to eight. The proof uses exact computer calculations
of differential ranks and weights.
\end{abstract}
\maketitle

\section{Introduction}
Dubrovin's conjecture \cite{Dubrovin} relates the quantum cohomology of a
Fano variety to its derived category. Its existence assertion predicts
that big quantum cohomology is generically semisimple if and only if the
derived category admits a full exceptional collection. For a coadjoint
variety, small quantum cohomology suggests the more precise prediction
that the residual category should be the derived category of a Dynkin
quiver, with an empty diagram in the even type $A$ cases.

Let $X$ be the closed orbit of a simple group in the projectivization of its irreducible representation of highest short root. In simply laced types all roots are regarded as short. Such an $X$ is called a coadjoint variety. Perrin and Smirnov \cite[Corollary~1.6 and \S1.2]{PS} proved
generic semisimplicity of its big quantum cohomology. By
\cite[Theorem~1.4]{PS}, in type $E_n$ the spectrum of the small quantum cohomology at quantum parameter $1$ has a unique nonreduced point, whose local algebra is the Jacobian algebra of the simple singularity of type $E_n$. For instance, in type $E_8$ this algebra is
\[
 \CC[u,v]/(\partial_u(u^3+v^5),\partial_v(u^3+v^5))
     =\CC[u,v]/(u^2,v^4).
\]
It has length eight. The other $232$ points are reduced.

Kuznetsov and Smirnov \cite[Conjecture~1.8]{KS} predicted in 2020 that the derived category of a coadjoint variety contains an invariant rectangular Lefschetz collection whose right orthogonal is the derived category of the Dynkin diagram on the short nodes, with zero orthogonal in type $A_{2m}$. In the example above this asks for $29$ consecutive twists of eight exceptional objects and for a description of all the objects right orthogonal to those $232$ bundles. The count $240-232=8$ predicts the rank of the residual Grothendieck group. It leaves the morphisms and compositions in the orthogonal undetermined.

We work over an algebraically closed field $\kk$ of characteristic zero. Write $\cD(X)=D^b(\operatorname{Coh}X)$ and $E(t)=E\otimes\OO_X(t)$, with $\OO_X(1)$ the positive generator for the varieties below. Brackets denote cohomological shifts. We write $\langle-\rangle$ for the smallest full triangulated subcategory closed under direct summands and containing the indicated objects. In a semiorthogonal decomposition the components generate and there are no morphisms in any degree from a later component to an earlier one. A subcategory is admissible if its inclusion has both adjoints. A collection is exceptional if the derived endomorphisms of each object are $\kk$ in degree zero and all derived morphisms from a later object to an earlier one vanish. It is strong if higher and negative morphisms vanish also in the other direction. A rectangular Lefschetz collection is obtained by repeating a fixed block in consecutive twists. Its residual category is the right orthogonal to its span.

\begin{theorem}\label{main}
Let $G$ be simply connected of type $E_n$ for $n=6,7,8$, over an
algebraically closed field $\kk$ of characteristic zero. Let $B$ be
the block of $n$ homogeneous bundles listed in \S\ref{blocks}. With
$X$ and $r$ as in the table
\[
\begin{array}{c|rrrrr}
 n&X&\dim X&r&nr&\operatorname{rk}K_0(X)\\\hline
6&E_6/P_2&21&11&66&72\\
7&E_7/P_1&33&17&119&126\\
8&E_8/P_8&57&29&232&240
\end{array}
\]
the concatenation
$B,B(1),\ldots,B(r-1)$ is an $\Aut(X)$-invariant exceptional collection. If $\cB$ is its span, then
\[
 \cR=\cB^\perp=\{T:\RH(\cB,T)=0\}\simeq D^b(\rep E_n).
\]
Here $\rep E_n$ denotes finite-dimensional representations of the quiver oriented along $1\to3\to4\to5\to\cdots\to n$ and $2\to4$.
\end{theorem}

Here $r$ is the Fano index, so $\omega_X=\OO_X(-r)$. Counting
positive roots outside the Levi gives the dimension, summing those
roots gives the index, and counting Bruhat cells gives the rank of
$K_0$. An invariant collection is allowed to permute adjacent
completely orthogonal objects. The classical types and $G_2,F_4$
are treated or recalled in \cite[\S1]{KS}, including the calculation
of Belmans, Kuznetsov and Smirnov \cite{BKS}.

\begin{corollary}
A coadjoint variety of any simple complex group admits a full exceptional collection. In particular the existence part of Dubrovin's conjecture holds for every such variety.
\end{corollary}
\begin{proof}
In type $E_n$ the rectangle is admissible, so $\cD(X)=\langle\cR,\cB\rangle$. The indecomposable projectives of an acyclic quiver form a full exceptional collection in an order compatible with their nonzero morphisms. Their Hom spaces are spanned by paths, and every representation has a projective resolution of length at most one. Inserting these projectives on the left of the rectangle gives $n+nr$ objects, hence $72$, $126$ and $240$ in the three cases. The same argument applies to the previously known residual categories, omitting the first block for zero residual category. Generic semisimplicity follows from \cite{PS}.
\end{proof}

\paragraph{Proof strategy.}
In type $E_7$ a quadric fibration identifies, up to shift, two
projections of twists of the same bundle that are nine steps apart.
In type $E_8$ the period is fifteen, and we obtain it from two Yoneda
products. A finite calculation with the dual block then shows that
fifteen consecutive projections generate the residual category.
A uniform bound on composites of morphisms invisible to these
generators forces two higher products to be nonzero. These products
allow us to discard seven of the generators.

\paragraph{Earlier collections.}
For $E_6$, Boboc's Lefschetz collection \cite[Theorem~4.8]{Boboc}
has block lengths $9,8,7,6,\ldots,6$. The preprint of Goel
\cite{Goel} announces a proof of the conjecture using the same
six-object rectangular block as in Theorem~\ref{main} and a covering
by copies of $F_4/P_1$. Our proof of fullness uses the two incidence
varieties associated with the end vertices of the $E_6$ diagram.
The rectangular blocks and the proofs of fullness for $E_7$ and $E_8$
give the two new cases.

\paragraph{Computer calculations.}
Exact arithmetic over $\QQ$ verifies the parabolic relations in
Lemma~\ref{relations} and the ranks of the differentials in
Proposition~\ref{ext}. Weight computations enter the proofs of
Propositions~\ref{smallperiod}, \ref{small}, \ref{yoneda} and
\ref{fifteen}, and a rational elimination enters Lemma~\ref{test}.
Section~\ref{computations} records the verification protocol and
the rank totals for all three root systems.

\paragraph{Notation.}
The letters $B,\cB,\cR$ denote the initial block, the subcategory
generated by its $r$ twists, and its right orthogonal. We write $\Pi$
for projection to $\cR$, $\tau$ for its polarization and $S$ for its
Serre functor. The root $\theta$ gives the twist $\OO_X(1)$.
For a Levi-dominant weight $x$, $U_x$ denotes the associated bundle
and $h(x)$ its central degree. The bundles denoted by $J$ or $J^\pm$
are the additional bundles in \S\ref{blocks}.

\section{Homogeneous bundles}\label{bundles}
Number the roots as in Bourbaki, with vertex $2$ attached to $4$. Use the negative Borel in the maximal parabolic $P_p$ defining $X$. Let $L$ denote its Levi subgroup. We write $\alpha_i,\omega_i,e_i,f_i$ for the simple roots, fundamental weights and positive and negative Chevalley generators. A digit string used as a weight, in particular in a subscript of $U$, denotes a sum of fundamental weights, for example $U_{17}=U_{\omega_1+\omega_7}$, and $0$ denotes the zero weight. For a Levi-dominant integral weight $x$, $U_x$ denotes the corresponding irreducible Levi representation and also its homogeneous bundle with trivial radical action. Write $V_x^G$ for the irreducible $G$-representation when $x$ is dominant. Put
\[
 (p,j)=(2,4),(1,3),(8,7)\quad(n=6,7,8),\qquad
 \theta=\omega_p,\quad F=\omega_j-\theta,\quad D=F-\theta=-\alpha_p .
\]
The highest root is $\theta$. Twisting adds $\theta$ to a weight. The central degree $h(x)=\langle x,\theta^\vee\rangle$ increases by two under a twist and decreases by one under $f_p$.

\subsection{The blocks}\label{blocks}
Consider first the bundle $C_1$. Its Levi representation is
\[
   C_1|_L=\OO\oplus U_F\oplus\OO(1).
\]
The central degrees are $0,1,2$. The generator $R=f_p$ acts by
the chain
\[
   \OO(1)\longrightarrow U_F\longrightarrow\OO
\]
of nonzero highest weight maps of weight $D$. The first map sends
a basis vector to a highest vector since $\theta+D=F$. The second
is evaluation against a highest vector of $U_F^\vee$, whose weight
is $D$ since the semisimple Levi representation is self-dual and
$h(D)=-1$. Each map is unique up to a scalar, and changing the bases
on the three constituents absorbs both scalars. Thus $C_1$ has
a filtration with successive quotients $\OO,U_F,\OO(1)$ in order
of increasing central degree.

For $q\ge 0$ the same three weights give a triangle indexed by
$(b,c)$, with vertices $(0,0),(q,0),(0,q)$. Put
\[
 C_q|_L=\bigoplus_{b,c\ge0,\ b+c\le q}U_{bF}(c).
\]
The radical action on these constituents is specified in
\S\ref{norm}. The blocks and the additional bundles to be projected are
\[
\begin{array}{c|l|l}
n&B&\text{additional bundles}\\\hline
6&\OO,C_1,U_1,U_6,U_{11},U_{66}&J^+=U_{111},\ J^-=U_{666}\\
7&\OO,U_7,U_{77},U_{777},C_1,A,C_2&J=U_{7777}\\
8&\OO,C_1,A,C_2,C_3,C_4,M,N&J=C_5 .
\end{array}
\]
We suppress the subscript $X$ on $\OO_X$. The constituents of $A$ in their prescribed order are
\[
\begin{array}{c|l}
 7&U_2(-1),U_7,U_5(-1),U_2\\
 8&\OO,U_1(-1),U_F,U_2(-1),\OO(1),U_1 .
\end{array}
\]
To specify $M,N$, replace each entry $v$ in column $a$ below by the pair
\[
 U_v(s),\quad U_v(c-h(v)-s),\qquad
 s=\left\lfloor(c-h(v))/2\right\rfloor-a.
\]
Use one copy if the two twists coincide. Read column $0$ before column $1$ and sort by decreasing central degree, preserving the order of ties.
\[
\begin{array}{c|c|l|l}
 &c&a=0&a=1\\\hline
 M&1&0,0,7,7,7,7,1,1,1,2,2,2,6,6,3,17,5&7,2\\
 N&2&0,7,1,1,2,3,17,77,11,27,12,22&0,1,11
\end{array}
\]

\subsection{The radical action}\label{norm}
We give $R=f_p$ as a sum of arrows between constituents. An arrow from $U_x$ to $U_y$ is the highest vector of weight $D$ in $\Hom(U_x,U_y)$ times a specified coefficient. The highest vector space is one-dimensional in each occurrence. Appendix~\ref{normalization} specifies the bases and the normalization
of each arrow. Changing those normalizations independently could
change the representation.

For $C_q$ take all arrows between indices in the triangle
\[
 (b,c)\longrightarrow (b-1,c),\qquad
 (b,c)\longrightarrow (b+1,c-1).
\]
All coefficients are $1$ with these exceptions. For $E_7$ in $C_2$ the arrow $(1,1)\to(0,1)$ has coefficient $-28/5$. For $E_8$ the second arrow for $b=1,2,3,4$ has coefficient $24/11,7/2,64/13,45/7$, respectively. For $A$ the arrows, indexed from zero, are
\[
\begin{array}{c|l}
 7&3\to1,\ 3\to2,\ 1\to0,\ 2\to0\\
 8&4\to2,\ 5\to2,\ 5\to3,\ 2\to0,\ 2\to1,\ 3\to1 .
\end{array}
\]
All coefficients are $1$ except for $3\to1$ in type $E_7$ and $5\to2$ in type $E_8$, of coefficients $3/10$ and $-2/3$. Appendix~\ref{arrows} gives the arrows of $M,N$.

In type $E_8$ a highest map $U_x\to U_y$ of semisimple Levi weight
$z$ is determined by its value on a lowest vector $\ell_x$.
Omitting the central coordinate, that value ranges over
\begin{equation}\label{lowest}
 u\in U_y[z-x],\qquad e_i^{x_i+1}u=0\quad(1\le i\le7).
\end{equation}
Here $U_y[\eta]$ denotes a weight space. The longest element in
type $E_7$ acts by $-1$, and these are the defining relations on
the lowest generator for the positive nilpotent algebra. The
arrows use $z=\omega_7$, with the central coordinate checked
separately.

\begin{lemma}\label{relations}
The lists define representations of $P_p$. The ranks of the nine bundles in type $E_8$, including the last bundle $J$, are as follows.
\[
\begin{array}{c|rrrrrrrrr}
 &\OO&C_1&A&C_2&C_3&C_4&M&N&C_5\\\hline
\text{rank}&1&58&1236&1578&27418&347188&63288&514710&3452510\\
\text{constituents}&1&3&6&6&10&15&29&22&21\\
\text{arrows}&0&2&6&6&12&20&93&45&30
\end{array}
\]
\end{lemma}
\begin{proof}
The Levi highest vector condition gives the relations with $e_i$ and the Serre relations in the direction $(\operatorname{ad}f_i)^{1-\langle\alpha_p,\alpha_i^\vee\rangle}R=0$. The remaining relation is
\[
 [R,[R,f_j]]=0 .
\]
For each listed arrow the kernel in the indicated weight has dimension one by the elimination procedures in Appendix~\ref{normalization}. For each ordered pair of constituents sum, over the length-two paths between them, the matrices
$R_2R_1 f_j-2R_2 f_j R_1+ f_jR_2R_1$ with their coefficients. The number of nonzero sums is zero in each bundle. In type $E_8$ the sum is a highest map of semisimple weight $\omega_6$, by the Chevalley commutators. Thus it suffices to add $f_7R_2R_1\ell_x-2R_2f_7R_1\ell_x$ in the target weight space, using \eqref{lowest}. The two occurrences of $R$ contribute the product
of their coefficients. In particular, in type $E_7$ the nonunit
coefficients $3/10$ and $-28/5$ give zero sums in $A$ and $C_2$,
respectively. The ranks in the table are sums of Weyl dimensions. The radical lowers the central grading, so the resulting nilpotent action integrates, compatibly with the algebraic Levi action.
\end{proof}

The quotient $C_1/\OO$ is $T_X$. Its two layers are the degree-one
and degree-two parts of $\mathfrak g/\mathfrak p_p$ and their arrow
is nonzero by the root string from $\theta$ to $\theta-\alpha_p$.
The extension of $T_X$ by $\OO$ is nonsplit because the arrow
$U_F\to\OO$ is nonzero. Any splitting would yield a
$G$-equivariant one by reductivity. As
$H^1(X,\Omega_X^1)\simeq\kk$ by the Schubert cell decomposition
and the Picard rank, this identifies $C_1$ with the unique
nontrivial extension up to isomorphism.

\section{Semiorthogonality and projected bundles}
Let $\rho$ be half the sum of positive roots. The Bott operation on a weight $x$ in an indicated subsystem sends $x+\rho$ to the dominant chamber by simple reflections and subtracts $\rho$. It returns zero at a singular weight, and otherwise records the resulting weight and the number of reflections at negative coordinates. Keep all central coordinates. In character calculations use the sign of the reflection word.

\begin{proposition}\label{ext}
For each $n$, the bundles in $B,B(1),\ldots,B(r-1)$ form an
exceptional collection. Each additional bundle is exceptional and can be inserted at the end of any one block with the same twist. In type $E_6$ the pairs $(U_1,U_6)$, $(U_{11},U_{66})$
and $(J^+,J^-)$ are each completely orthogonal within a twist. For additional bundles $H,H'$ these are all nonzero $\Ext^k(H(t),H')$ for $1\le t\le(r-1)/2$. Each entry $(t,k)$ denotes one trivial representation.
\[
\begin{array}{c|l|l}
 n&(H,H')&(t,k)\\\hline
6&\text{same sign}&(3,6)\\
6&\text{opposite signs}&(2,4),(5,10)\\
7&(J,J)&(4,8),(8,16)\\
8&(J,J)&(5,10),(9,18),(14,28)
\end{array}
\]
For $(r-1)/2<t<r$ exchange $H,H'$ and replace $(t,k)$ by $(r-t,2r-1-k)$.
\end{proposition}
\begin{proof}
For two bundles $E,E'$ put $M'=E^\vee\otimes E'(-t)$. By derived Frobenius reciprocity, the multiplicity complex for $V_\lambda^G$ in $\RH_X(E(t),E')$ is $\RH_{P_p}(V_\lambda^G,M')$. This is computed by Lie algebra cohomology of the radical followed by Levi invariants. Equivalently use the parabolic Bernstein--Gelfand--Gelfand resolution \cite{Lep}, \cite[Theorem~3.3]{Weyman}. The generalized Verma modules induced from the opposite parabolic restrict by Poincar\'e--Birkhoff--Witt to relatively free modules for the negative parabolic. Thus in degree $k$ the terms are
\begin{equation}\label{bgg}
 \bigoplus_{\ell(u)=k}\Hom_L(U_{u(\lambda+\rho)-\rho},M'),
 \qquad u\in W_L\backslash W\text{ minimal},
\end{equation}
where $W_L,W$ are the Levi and full Weyl groups. We calculate the ranks in \eqref{bgg} over $\QQ$.
\begin{enumerate}
\item For every ordered pair and $1\le t\le(r-1)/2$, and for $t=0$ on the diagonal and from later to earlier entries, form the Levi character of $M'$. In type $E_6$ include both directions at $t=0$ for the three
completely orthogonal pairs of the statement. Use the dual weight $-w_Lx$, with $w_L$ longest in $W_L$. For a tensor product add every weight of the second factor with multiplicity to the highest weight of the first, then apply signed Levi Bott. Apply full Bott to each resulting highest weight $x$ to group the summands of \eqref{bgg} by $(\lambda,k)$, discarding singular weights.
\item For fixed $\lambda$ join vertices $x,y$ in degrees $k,k+1$
if $x-y$ is a positive integral multiple of a positive root $\beta$.
Equality of the squared norms of $x+\rho$ and $y+\rho$ then gives
$y+\rho=s_\beta(x+\rho)$. Since $\lambda+\rho$ is regular and the
lengths differ by one, these pairs are precisely the Bruhat covers
between the chosen representatives. Their standard maps of generalized
Verma modules are nonzero by \cite[Proposition~3.7]{Lep}.

To see why the minimal representatives matter, write
$x=u(\lambda+\rho)-\rho$ and $y=v(\lambda+\rho)-\rho$. The kernel
of the ordinary Verma module of weight $x$ mapping to the parabolic
one is the sum of the Verma submodules indexed by $s_i u$ for
$i\ne p$. By the linkage criterion, a composition factor of highest
weight $y$ in such a summand would require $s_i u\le v$. Their
lengths agree, so $v=s_i u$, contrary to minimality of $v$.
Thus the ordinary cover map survives the passage to the parabolic
quotient.

Write $x-y=\sum d_i\alpha_i$. To compute a lowering polynomial for
the map, replace $x_p$ by $d_p$ and use the finite-dimensional
highest weight module of this modified weight. Up to $d_i$ lowering
steps at each vertex, the word relations agree with those in the
generalized Verma module. The only additional defining relation is
generated by $f_p^{d_p+1}$ on the highest vector. Raising operators
$e_i$ with $i\ne p$ are unchanged on the corresponding words.
\item Starting at the modified highest vector, use the raising-coordinate elimination of Appendix~\ref{normalization} for the full root system, retaining the lowering words for each basis row. At the final difference $(d_i)$ take the joint kernel of $e_i$, $i\ne p$. Its dimension is one on every edge used here. A generator in lowering words gives the desired polynomial. Apply it on the highest matrices for $x$ with each $f_i$ acting by $\Theta\mapsto f_i^{E'}\Theta-\Theta f_i^E$. This gives the differential block up to a nonzero scalar. For $E_8$ evaluate the result on each source lowest vector, which preserves rank by \eqref{lowest}.
\item In each individual differential, take one vertex per distinct
Levi highest weight, grouping all its copies. The bipartite graph
of covers is a forest. This is checked by joining the components at the ends of each successive edge. No edge has both ends in a single component before it is added. Thus the edge scalars can be absorbed by rescaling vertices along the trees. For each $\lambda$ compute the ranks $r_k$ out of degree $k$
with all edge scalars one. If $d_k$ is the dimension in degree $k$,
the cohomology multiplicity is $d_k-r_{k-1}-r_k$.
\end{enumerate}
In the third step the contribution of a word $f_{i_1}\cdots f_{i_m}$ on a highest matrix $\Theta$ can equivalently be written
\[
 \sum_{I\sqcup J=\{1,\ldots,m\}}(-1)^{|J|}
 f_{i_{a_1}}^{E'}\cdots f_{i_{a_s}}^{E'} \Theta
 f_{i_{b_t}}^E\cdots f_{i_{b_1}}^E ,
\]
where $I=\{a_1<\cdots<a_s\}$ and $J=\{b_1<\cdots<b_t\}$. In particular the order on the right is reversed. Every occurrence of $f_p$ moves to an adjacent constituent using the specified arrow, and the other operators stay within a constituent. This gives both a test for possible nonzero entries and their exact values. The rescalings in the last step need only apply to one differential at a time. Its rank, and hence the cohomology dimension obtained from the two adjacent ranks, is independent of them.

Section~\ref{ranks} gives the rank totals and explains how to compute
the ranks for the largest bundles without forming the full matrices.
The surviving terms are precisely the diagonal scalars at $t=0$ and the entries of the proposition at positive $t$. Serre duality gives the remaining twists.
\end{proof}

The contact filtration of $T_X$ has pieces $U_F,\OO(1)$. Since $F+\rho$ is singular on the $p$-wall, $H^0(T_X)=\mathfrak g$, the Lie algebra of $G$. Thus the connected automorphism group is the adjoint group. Up to inner automorphisms, automorphisms induce diagram automorphisms, since the centralizer of $G$ acts through $N_G(P_p)/P_p=1$. In type $E_6$ the diagram involution fixes $C_1$ and exchanges
the members of two orthogonal pairs within the block. Each exchange
permutes adjacent objects with zero morphisms in both directions.
Hence it preserves the exceptional collection up to these exchanges
and fixes its span. This proves the asserted invariance.

Write $\cB_t=\langle B(t)\rangle$, and let $\Pi=\mathbb L_{\cB}$ be the projection onto $\cR$ by left mutation. For an admissible subcategory with inclusion $\iota$ and right adjoint $\iota^!$, left mutation takes the cone of the counit $\iota\iota^!\to\id$. The residual polarization
\[
 \tau=\mathbb L_{\cB_0}\circ(-\otimes\OO(1))|_{\cR}
 \quad\text{satisfies}\quad \tau^r\simeq S^{-1}[2r-1],
\]
where $S$ is the Serre functor of $\cR$ \cite[\S1]{KS}. In particular $\tau$ is an autoequivalence. Put $J_i=\tau^i\Pi J$ for every integer $i$, with signs in type $E_6$. Use the same notation for any additional bundle $H$. Then
\begin{equation}\label{back}
 H_t=\Pi(H(t)),\qquad
 \RH(H_t,H'_s)\simeq\RH_X(H(t),H'(s))\qquad(0\le s\le t<r).
\end{equation}
The target only crosses blocks $s,\ldots,0$ in this order. The source is left orthogonal to those blocks by Proposition~\ref{ext}. Projection of the source does not change maps into $\cR$. These identifications are induced by projection and respect compositions. The formula for $\tau$ gives the first equality by induction.

\section{Finite generation calculations}\label{gen}
\begin{lemma}\label{anchors}
On any maximal parabolic quotient $G/P_d$, write $W_d$ for the Weyl group of the Levi. Let $\sigma>0$ be rational with $\sigma\langle\omega_d,\alpha^\vee\rangle$ nonintegral whenever the pairing with the root $\alpha$ is nonzero. A generating set consists of the $U_x$ with
\[
 x=w^{-1}(\rho+\lfloor\sigma w\omega_d\rfloor)-\rho+s\omega_d,
 \qquad w\in W/W_d\text{ minimal},
\]
for any fixed $s\in\ZZ$. The floor is taken in fundamental weight coordinates. Denote the set of weights by $\mathcal G_d(\sigma,s)$.
\end{lemma}
\begin{proof}
Take $s=0$, put $z=\rho-\sigma\omega_d$ and write $x_w$ for the indicated weight. The coordinates of $w(x_w+z)$ lie in $(0,1]$. Since $w$ preserves positivity of Levi positive roots, $x_w$ is Levi dominant. For any Levi-dominant integral $\nu$, $\nu+z$ is regular and strictly Levi dominant. Let $w$ send it to the dominant chamber. This is a minimal representative, and $\mu=w(\nu-x_w)$ is dominant integral by the coordinate bounds.

Induct on the squared norm of $\nu+z$ for an invariant inner product. Tensor $U_{x_w}$ with the trivial bundle of fiber $V_\mu^G$. Its Levi character is obtained by adding weights $\beta$ of $V_\mu^G$ to $x_w+z$, applying the signed chamber rule in the Levi and subtracting $z$. Indeed $z-\rho$ is Levi invariant. The norm $\|x_w+z+\beta\|$ has a unique maximum at $\beta=w^{-1}\mu$, of multiplicity one, by the weight polytope and strict dominance. This term gives $\nu$. All other terms are known by induction, so filtering by central degree and taking summands gives $U_\nu$. Bounded norm contains only finitely many lattice translates. All negative line bundles now lie in the thick span. They generate by resolving a coherent sheaf by sums of negative twists and truncating beyond the dimension, where the connecting Ext vanishes. A simultaneous twist is an equivalence.
\end{proof}

\subsection{Filtering and twisting}
Fix a thick subcategory $\cC$, for instance the kernel of an exact
functor. Call a weight known when its irreducible bundle lies in $\cC$.
If a bundle in $\cC$ has all its unknown constituents in the same
central degree $h$, then these too are known. The radical lowers
degree, so each layer is semisimple. Removing the other layers by
triangles leaves a direct sum containing all unknown constituents. In particular one can use the bundles of the given block and, for known $x$, the tensor products $U_x\otimes V_b^G$. The second factor defines a trivial vector bundle on $X$, so the tensor product is a sum of copies of $U_x$ after one forgets equivariance. The homogeneous filtration of this sum provides the new information.

For the character computations, if $W_H\subset W_K$ are standard Weyl subgroups with longest elements $w_H,w_K$, branch from $K$ to $H$ by applying the Demazure operators for $w_Hw_K$ to the highest monomial, then signed Bott for $H$. This follows from length additivity in $w_K=w_H(w_Hw_K)$. The simple operator sends $e^x$ to $(e^x-e^{s_i x-\alpha_i})/(1-e^{-\alpha_i})$, with $s_i$ the simple reflection. Tensor products are calculated as in Proposition~\ref{ext}.

Suppose now that $\cC=\Pi^{-1}\cM$ for a thick $\tau$-stable subcategory $\cM\subset\cR$, possibly zero. Then
\[
 \cC=\langle\cM,\cB_0,\ldots,\cB_{r-1}\rangle
 =\langle\cB_0,\cM(1),\cB_1,\ldots,\cB_{r-1}\rangle .
\]
For $M'\in\cM$ and $B'\in\cB_0$, Serre duality identifies $\RH(M'(1),B')$ with the dual of $\RH(B'(r-1),M'[\dim X])$, which vanishes. Also $\RH(\cB_j,\cM(1))=0$ for $1\le j<r$ by twisting back. Left mutation of $\cM(1)$ through $\cB_0$ has image $\tau\cM=\cM$. Removing the first or last block needs only admissibility of that block. Thus for $W\in{}^\perp\cB_0$,
\begin{equation}\label{rotation}
 W\in\cC\quad\Longleftrightarrow\quad W(-1)\in\cC ,
\end{equation}
since $W(-1)\in\cB_{r-1}^\perp$. For $W=U_x$ a sufficient test for orthogonality is singularity of $z+\rho$ for every Levi constituent $U_z$ of $U_x^\vee\otimes B_i$, for every entry $B_i$ of the initial block.

\subsection{Incidence varieties}
For $Y=G/P_d$ and $Z=G/(P_p\cap P_d)$ let $a:Z\to X$, $b:Z\to Y$ be the projections. For a common Levi-dominant weight $v$ write $U_v^Z$ for the irreducible bundle on $Z$ and set
\[
 T_{v,t}(U)=Ra_*(U_v^Z\otimes b^*U)\otimes\OO_X(t),
 \qquad \Phi_t=T_{0,t}.
\]
If the images of one generating set of $Y$ lie in $\cC$, then all images do. For $U=U_x$ on $Y$, restrict to the common Levi, tensor with $U_v^Z$, add $t\theta$, and apply Bott in $L$ to each constituent. The fiber of $a$ is $P_p/(P_p\cap P_d)$, the partial flag variety of $L$ for the restricted parabolic. On this fiber each irreducible bundle either has zero cohomology or has a single nonzero cohomology group. If its weight is $z$ and $u$ sends $z+\rho$ into the open Levi chamber, the result on $X$ is $U_{u(z+\rho)-\rho}[-\ell(u)]$. The difference between $\rho$ and the Levi half-sum is invariant under the Levi Weyl group. This gives the associated layers of the derived pushforward. In the $h$-filtration before pushing forward, degree-zero radical operators belong to the radical of $P_d$ and act trivially on both factors. The layers therefore split, and Bott reflections preserve $h$. Hence if all unknown outputs have one degree $h$, every such output is known, regardless of its cohomological shift.

\section{Periods and generation in types \texorpdfstring{$E_6,E_7$}{E6, E7}}\label{smalltypes}
For $E_6$ use $J_i=J_i^+$ unless the sign is displayed. We first
isolate the functorial argument common to both incidence varieties.

\begin{lemma}\label{oneinput}
Let $E$ be an exceptional object in a generating set of $\cD(Y)$,
with all other members in $E^\perp$. Suppose a $\kk$-linear exact
functor $\mathcal F$ with a differential graded lift kills the other
members. Then for every $U$ there is a natural isomorphism
\[
 \mathcal F(U)\simeq\RH_Y(E,U)\otimes\mathcal F(E).
\]
\end{lemma}
\begin{proof}
Left mutation through $E$ sends $E$ to zero, fixes the other members
and maps $\cD(Y)$ onto $E^\perp$. Thus the other members generate
$E^\perp$. Applying $\mathcal F$ to the triangle
\[
 \RH_Y(E,U)\otimes E\longrightarrow U\longrightarrow \mathbb L_E U
\]
kills the third term. Compatibility of the lift with tensoring by
perfect complexes of vector spaces identifies the first term after
applying $\mathcal F$.
\end{proof}

\begin{proposition}\label{smallperiod}
For every integer $i$ we have
\[
 J_{i+6}^{\pm}\simeq J_i^\mp[11]\quad(E_6),\qquad
 J_{i+9}\simeq J_i[17]\quad(E_7).
\]
\end{proposition}
\begin{proof}
Take $\cC=\ker\Pi=\cB$. For $E_6$ take $d=1$, for $E_7$ take $d=7$. Use the following incidence data, where $s_6$ is chosen to make the maximum first coordinate in the set equal to three.
\[
\begin{array}{c|c|c|c|c|c|c}
 n&\text{weights on }Y&\dim Y&-K_Y& a\text{-fiber}&t& m\\\hline
 6&\mathcal G_1(101/100,s_6)&16&12\omega_1&\PP^5&6&3\\
 7&\mathcal G_7(899/100,-4)&27&18\omega_7&Q^{10}&9&4
\end{array}
\]
Here $Q^{10}$ is a smooth quadric. Each set contains $m\omega_d$. For all other weights $x$ in it, $x-m\omega_d+\rho$ is singular and $\Phi_t(U_x)$ belongs to $\cB$.

To enumerate any set $\mathcal G$ start with $\omega_d$ and reflect at every positive coordinate, recording the first shortest path to each orbit point for the inverse action in Lemma~\ref{anchors}. For $E_6$ start with the eleven twists $0,\ldots,10$ of the five irreducible entries and $U_4(-1),\ldots,U_4(8)$ from $C_1$. Apply the single-degree rule of \S\ref{gen} to $U_x\otimes V_b^G$ for
\[
 |h(x)-10|\le21,\quad \dim U_x\le10000,\quad b=1,6,2,3,5,4,11,66.
\]
Here and below $\dim U_x$ denotes fiber dimension. Repeat until no change. This yields 307 weights. Branching from $D_5$ to $A_4$ and applying Bott in $A_5$ to the other 26 inputs yields no weight outside this list.

For $E_7$ the needed 145 weights have the following twists.
\[
\begin{array}{c|ccccc}
\text{weight}&0,7,77,777&3&2&5,6&33\\\hline
\text{twists}&[0,16]&[-1,14]&[0,15]&[0,14]&[-2,12]
\end{array}
\]
All intervals here contain integers only. The first two columns follow from the block. The restriction of $V_7^G$ has constituents $U_7,U_7(-1),U_2(-1)$, giving the third. Now $A$ gives weight $5$, and the adjoint representation with constituents $\OO(1),\OO(-1),\OO,U_F,U_F(-1),U_6(-1)$ gives weight $6$. Finally use $C_2$. For the 55 other inputs the branch $E_6$ to $D_5$ followed by Bott in $D_6$ gives the following twists for $\Phi_8$.
\[
\begin{array}{c|c@{\qquad}c|c}
0&3,4,5,6,7,8&7&2,4,5,6,8\\
77&1,4,5,8&777&0,4,8\\
2&2,4,7&3&2,3,5,6\\
33&1,4&5&2,4,6
\end{array}
\]
Adding one gives the required containment for $\Phi_9$.

The object $\OO_Y(m)$ is exceptional and the singularity test puts
every other generator in $\OO_Y(m)^\perp$. Pullback, tensor product,
proper pushforward and mutation all have differential graded lifts,
so Lemma~\ref{oneinput} applies to $\Pi\Phi_t$. On $\OO_Y(m)$ relative
Bott gives $U_{m\omega_d}(t)$ before projection. Its projection is $J_t$
by \eqref{back}. Hence
\[
 \Pi\Phi_t(U)\simeq\RH_Y(\OO_Y(m),U)\otimes J_t.
\]
For $U=\OO_Y(m)\otimes K_Y$, Serre duality makes the right hand side
$J_t[-\dim Y]$. On the other hand, relative Bott gives
\[
 \Phi_6(\OO_Y(-9))=J^-[-5]\quad (E_6),\qquad
 \Phi_9(\OO_Y(-14))=J[-10]\quad (E_7).
\]
Comparing after projection yields shifts $16-5=11$ and $27-10=17$.
Translation by $\tau$ and, in type $E_6$, diagram symmetry give the
formulas for all indices.
\end{proof}

\begin{proposition}\label{small}
The objects $J_i$ with indices from the following lists generate $\cR$
in the corresponding types.
\[
 (0,4,1,5,2,6)\quad(E_6),\qquad (5i)_{0\le i\le6}\quad(E_7).
\]
\end{proposition}
\begin{proof}
Let $\cM$ be the thick span of the stated projections and
$\cC=\Pi^{-1}\cM$. We enlarge the set of known weights using the
operations in \S\ref{gen}. Each operation remains valid when further
weights become known.

\par\smallskip\noindent\emph{Type $E_6$.} Add $J^+(i)$ for $i=0,1,2,4,5$ and $J^-(0)$ by Proposition~\ref{smallperiod} and \eqref{back}. Repeat the tensor rule in the proof of Proposition~\ref{smallperiod} to closure. Make four passes, each consisting of the following incidence calculation with $d=1$, the same calculation with $d=6$ obtained by reversing the diagram on input and output, and tensor closure. This does not require diagram invariance of $\cM$. Take
\[
 v=0,3,4,5,6,66,33,55,44,36,46,56,\qquad -3\le t\le10.
\]
Test whether all constituents for $\mathcal G_1(101/100,s)$ are known for some $-11\le s\le10$. If so, apply the single-degree rule to $T_{v,t}$ on the following weights, in the order displayed, adding $i\omega_1$ for $i=-15,\ldots,11$.
\[
 0,2,3,4,5,6,22,23,26,33,34,36,44,45,46,55,56,66,666,222.
\]
This gives 3024 weights, including $J^\pm(0),\ldots,J^\pm(10)$. The period makes $\cM$ stable under $\tau$. Of the 72 weights in $\mathcal G_2(1/100,10)$ only $444$ is missing. Its twist by $-1$ is known and all first-block constituents pass the singularity test in \eqref{rotation}. This completes the list.
\par\smallskip\noindent\emph{Type $E_7$.} To the 145 weights add $J(t)$ for $t=9,10,11,12,14,15,16$, by reducing $5i$ modulo nine. Use tensors with $b=7,1,2,6,77$ and the following incidence tests $(v,t,s)$ on $\mathcal G_7(899/100,s)$.
\[
\begin{gathered}
 (0,t,-4),\quad t=8,\ldots,12,14,\ldots,16,\\
 (0,7,-3),\quad(0,13,-5),\quad(6,10,-5),\quad(6,11,-6).
\end{gathered}
\]
When the constituent test passes use $T_{v,t}$ on all weights $\sum x_i\omega_i$ of $Y$ with $\sum_{i<7}x_i\le2$ and $-17\le x_7\le6$. Iterate the two rules. As soon as $J(8),\ldots,J(16)$ are known the period gives $\tau$-stability, so allow \eqref{rotation} as well. It suffices to use known tensor and twist inputs with $-1\le x_1\le15$ and other coordinates at most five. The calculation reaches all 126 weights of $\mathcal G_1(849/100,8)$.

The bounds refer to inputs only, so an output outside them is retained. Lemma~\ref{anchors} gives $\cC=\cD(X)$ in both cases. Since $\Pi$
is the identity on $\cR$, this implies $\cM=\cR$.
\end{proof}

\section{Two Yoneda products in type \texorpdfstring{$E_8$}{E8}}\label{products}
Put $J=C_5$. We compute two products needed for the period.
\begin{proposition}\label{yoneda}
For both orders $(i,j)=(5,9),(9,5)$ the composition
\[
 \Ext^{2i}(J(i),J)\otimes\Ext^{2j}(J(14),J(i))
 \longrightarrow\Ext^{28}(J(14),J)
\]
is nonzero.
\end{proposition}
\begin{proof}
The data are defined over $\QQ$, so we may prove nonvanishing over $\CC$. Let $\mathfrak u$ be the radical Lie algebra of $P_8$. Its contact grading is $\mathfrak u=\mathsf W\oplus\CC z$ of degrees $-1,-2$, with $\mathsf W$ the minuscule $E_7$-module of highest weight $\omega_7$. The bracket is its invariant symplectic form times $z$. These are the two root layers, and the bracket is nonzero by addition of roots.

\smallskip\noindent
\emph{Step 1. Reduction to one constituent.}
The invariant Ext complex is
\[
 \Hom_L(\wedge^\bullet\mathfrak u,\Hom(J(t),J))
\]
with the Chevalley--Eilenberg differential. Composition is exterior multiplication with composition of coefficients. Filter decreasingly by the difference of the untwisted central degrees of the source and target constituents of $J$. The radical action increases the difference, the bracket preserves it, and products add the differences. In cohomological degree $k$ the possible values are $k-2t$ and $k+1-2t$ according as zero or one argument is $z$.

The first cohomology page uses the semisimple constituents. Applying the trivial-representation test of \eqref{bgg} to the $21^2$ constituent pairs gives the following data. In addition to the three rows there are only the dimensions $1,2,1$ in degrees $0,1,2$ at $t=5$. The weight displayed includes the central coordinate. Write $D_k$ for the irreducible $E_7$-module obtained by omitting this coordinate.
\[
\begin{array}{c|c|c|c}
 t& k&\text{weight giving the trivial representation}&\text{multiplicity}\\\hline
 5&10&4\omega_1+\omega_6-11\theta&1\\
 9&18&5\omega_6-19\theta&1\\
 14&28&10\omega_7-29\theta&1
\end{array}
\]
In each row the source and target are both the constituent $U_{5F}$ before twisting. Denote its semisimple module by $A_*=V_{5\omega_7}^{E_7}$. All three entries are isolated in cohomological degree and their filtration index is zero. Every differential raises the cohomological degree by one, so
these three entries survive unchanged. The spectral sequence respects
composition by additivity of the filtration index. Nonvanishing on
this page therefore suffices. With trivial radical action a pure $\mathsf W$-form is closed and a pure $\mathsf W$-boundary is divisible by the symplectic form. We shall restrict to a Lagrangian subspace.

\smallskip\noindent
\emph{Step 2. Restriction to a Lagrangian subspace.}
Grade by $2\omega_7^\vee$ for $E_7$. With $\mathsf U=V_{\omega_6}^{E_6}$ the decomposition is
\[
 \mathsf W=\mathbf1_3\oplus \mathsf U_1\oplus \mathsf U^\vee_{-1}\oplus\mathbf1_{-3}.
\]
Take a unit highest vector $\xi$, and put $\mathsf W_+=\CC\xi\oplus \mathsf U$. The degree $-2$ piece of the Lie algebra of $E_7$ is a copy of $\mathsf U$. Choose root vectors $f_s$ in it taking $\xi$ to an orthonormal weight basis $u_s$ of $\mathsf U$ for a compact-form inner product. Their adjoints $e_s$ satisfy $e_su_l=\delta_{sl}\xi$. Let $v$ be a lowest vector of $A_*$ of degree $-15$. It is killed by every $f_s$. Write $(\, ,\,)$ for an invariant nondegenerate bilinear form on $A_*$.

For $k=10,18$ there is a highest wedge in $\wedge^k \mathsf W_+$ of weight that of $D_k$, containing $\xi$. Generate the weights of $\mathsf W$ by simple reflections of $\omega_7$. Order the 27 weights of degree one lexicographically in $E_7$ fundamental coordinates, starting at zero. For $k=18$ use the indices
\[
 0,2,3,5,6,9,10,11,13,14,15,17,20,21,23,24,26 .
\]
For $k=10$ take the ten weights of maximal $3\omega_1^\vee$-degree for $E_6$, omitting $\gamma=\omega_1-\omega_6+\omega_7$. In fact the degrees are $2,-1,-4$ with multiplicities $10,16,1$. The two chosen subsets are closed under raising in $E_6$ and their sums are $5\omega_6-\omega_7$ and $4\omega_1+\omega_6-\omega_7$, respectively. These checks use the coordinate rows $(2,3,4,6,5,4,3)$ and $(4,3,5,6,4,2,0)$ for the two gradings. Wedging with $\xi$ kills the remaining positive root actions.

Project $\wedge^k \mathsf W$ equivariantly onto the copy of $D_k$ generated by this wedge and embed it in $\operatorname{End}A_*$ by the multiplicity-one calculation above. Denote the composite by $\pi_k$. The resulting cochain is nonzero on $\mathsf W_+$, hence represents the desired class. Define $A_*$-valued forms
\[
 X_k(z')=\pi_k(\xi\wedge z')v\quad(z'\in\wedge^{k-1}\mathsf U),\qquad
 Y_k(z')=\pi_k(z')v\quad(z'\in\wedge^k \mathsf U).
\]
The top layers of $D_{10},D_{18}$ have degrees $12,20$ and are the $E_6$-modules
$R_*=V_{4\omega_1+\omega_6}^{E_6}$ and $B_*=V_{5\omega_6}^{E_6}$. These are the images of $X_{10},X_{18}$, since a nonzero highest operator cannot kill the lowest cyclic generator $v$. The degrees of the images of $X_k,Y_k$ are $k+2-15,k-15$.

\smallskip\noindent
\emph{Step 3. The sign and the extremal line.}
Set $\partial X_k=\sum_s u_s^*\wedge f_sX_k$. On the components paired with $X_{18}$ and $X_{10}$, respectively, there are positive real numbers $n_k$ such that
\begin{equation}\label{der}
 n_kY_k=\partial X_k\qquad(k=10,18).
\end{equation}
The operator $\sum_s f_se_s$ on the next layer below the top of $D_k$ is $E_6$-equivariant and positive definite. A kernel summand would have a highest vector killed by the $e_s$ and all $E_6$ raising operators, impossible in $D_k$. This layer is a quotient of $\mathsf U$ tensored with the top, hence multiplicity free by the minuscule tensor rule. Use the positive eigenvalue on the requisite dual summand, or one if it is absent. On operators the Lie algebra acts by commutators. On pure $\mathsf U$-wedges $e_s$ acts by wedging $\xi$ after contraction against $u_s^*$. Evaluating the sum of commutators on $v$ and using $f_sv=0$ proves \eqref{der}.

Take squared root length two and write $H=2\omega_7^\vee$ in the Lie algebra of $E_7$. Its squared length is six. The sum of the $27$ coroots $[e_s,f_s]$ is $9H$, by $E_6$-invariance and pairing with $H$. The quadratic Casimirs satisfy
\[
 \Omega_7=\Omega_6+H^2/6+9H+2\sum_s f_s e_s.
\]
On $R_*,B_*$ the eigenvalues of $\Omega_6$ are respectively $108,340/3$, by $(\lambda,\lambda+2\rho_{E_6})$ with $\rho_{E_6}$ the half-sum for $E_6$. Subtracting the scalar identities at degrees $k+2$ and $k$ gives $n_{10}=10$ and $n_{18}=18$ whenever the respective summands occur.

Transposition for the invariant form acts by a sign on each $D_k$ by multiplicity one. Evaluate the matrix product by $\Theta\mapsto(v,\Theta v)$. Up to a common sign, after removing the factor $\xi^*$ the result is the bilinear wedge pairing
\[
 (X_{10}\wedge Y_{18})+(Y_{10}\wedge X_{18})
 =(n_{18}^{-1}+n_{10}^{-1})(\partial X_{10}\wedge X_{18}).
\]
Moving $u_s^*$ through the form of degree nine contributes a minus sign, and transferring $f_s$ across the pairing contributes another. Reversing the order changes at most the overall sign.

It remains to show that the wedge pairing on the right is nonzero.
The ten maximal weights above give the unique highest line of weight $5\omega_1$ in $\wedge^{10}\mathsf U$, since they exhaust the maximal degree. Thus $B_*^\vee$ occurs once. On this copy the map
\[
 \wedge^{10}\mathsf U\longrightarrow \mathsf U\otimes\wedge^9 \mathsf U
 \xrightarrow{1\otimes X_{10}}\mathsf U\otimes R_*
\]
is nonzero. The term with first factor $u_\gamma$ is nonzero by the chosen nine weights. It cannot cancel with the other terms. There is at most one copy of $B_*^\vee$ in $\mathsf U\otimes R_*$.

To check the final Lie action take $\eta=5\omega_1-5\omega_7$ in $A_*$. It is extremal, of degree $-5$, and is the highest weight of that dual summand. The vector $\eta/5$ is a weight of $\mathsf W$. The root $\alpha=\omega_7-\gamma$ has simple coordinates $(0,1,1,2,2,2,1)$ and $\langle\eta,\alpha^\vee\rangle=-5$. Raising by $\alpha$ takes the extremal line nontrivially to
\[
 \eta+\alpha=4\omega_1+\omega_6-5\omega_7.
\]
This space is one-dimensional. A Weyl element takes $\eta$ to $-5\omega_7$ and, after a further $E_6$ action, $\alpha$ to $\alpha_7$, since the roots with seventh simple coordinate one form a single $E_6$ orbit. The resulting line is obtained by one simple raising step. Before conjugation it is precisely the highest line of the image of $X_{10}$. Therefore $f_\gamma$ takes that line nontrivially back to the $\eta$-line. The action $\mathsf U\otimes R_*\to A_*$ is nonzero on the unique $B_*^\vee$ by equivariance. This proves that $\partial X_{10}$ is nonzero there.

Finally $\wedge^{17}\mathsf U$ is dual to $\wedge^{10}\mathsf U$ by volume. Its unique $B_*$ maps nontrivially by $X_{18}$. The relevant copies in $A_*$ pair perfectly, since the extremal line has multiplicity one and the form is nondegenerate. The wedge pairing is thus a nonzero scalar times $\dim B_*$, by taking the trace in volume-dual bases. This completes both product tests.
\end{proof}

\section{The period and fullness in type \texorpdfstring{$E_8$}{E8}}
We first prove $J_{i+15}\simeq J_i[29]$ and then deduce that
fifteen consecutive terms generate $\cR$.

\subsection{The weight operations}\label{weightops}
Fix a thick subcategory $\cC\subset\cD(X)$. We keep a set of weights
$x$ for which $U_x\in\cC$ has been proved, initially empty.
The bundle inputs are all entries of $B(t)$, $0\le t\le28$, and
the twists of $J$ specified in each calculation. The tensor and
twist inputs are known weights $x$ with
\begin{equation}\label{bounds}
 -8\le x_8\le27,\qquad 0\le x_i\le7\quad(i<8).
\end{equation}
Outputs outside \eqref{bounds} are retained. We use the following
four rules, with the hypotheses for twists and dual objects justified
in \S\ref{dualtwists}.
\begin{enumerate}
\item[\textup{(R1)}] \emph{Bundle.} For a bundle input lying in
$\cC$, remove all known constituents. If the remaining weights have
a single central degree, record all of them.
\item[\textup{(R2)}] \emph{Tensor.} For known $x$ satisfying
\eqref{bounds}, apply the same single-degree test to
$U_x\otimes V_b^G$, where $b=1,2,7,8,88$.
\item[\textup{(R3)}] \emph{Adjacent twists.} This requires
$\cC=\Pi^{-1}\cM$ with $\tau\cM=\cM$. For the pair
$U_x,U_x(-1)$ test whether $I(x)\subseteq A_{\mathrm{dual}}$.
If so, either member implies the other. Apply \eqref{bounds}
to the known member and always compute $I(x)$ at the upper twist.
Initially $A_{\mathrm{dual}}=\varnothing$.
\item[\textup{(R4)}] \emph{Dual objects.} Under the same hypothesis,
if both members are known and $I(x)\setminus A_{\mathrm{dual}}=\{i\}$,
adjoin $i$ to $A_{\mathrm{dual}}$ provided $\RH(U_x,B_i)\ne0$.
\end{enumerate}
Here $B_0,\ldots,B_7$ are the eight entries of the initial block,
numbered from zero. The set $I(x)$ consists of the indices $i$ for
which some constituent $U_y$ of $B_i$ and some constituent $U_z$
of $U_x^\vee\otimes U_y$ give regular $z+\rho$. Thus $I(x)$ contains
every index where $\RH(U_x,B_i)$ can be nonzero, by Bott's theorem
and the homogeneous filtration. In particular, when the list of dual
objects is empty, \textup{(R3)} follows from \eqref{rotation}.
The proofs of \textup{(R1)} and \textup{(R2)} are in \S\ref{gen}.

Each rule remains valid after further weights or indices have been
recorded. Iterating any permitted subset of the rules to closure is
finite, because the bounded set of inputs has only finitely many
outputs. The calculation of the period also uses the following
operation on two central degrees.

\subsection{Two central degrees}
Let $\cC=\ker\Psi$ for an exact functor
$\Psi\colon\cD(X)\to D^b(\kk)$ with finite-dimensional values.
Suppose a bundle in $\cC$ has unknown constituents only at central
degrees $u<v$. Write $L_u,L_v$ for the sums of the unknown
constituents of the two degrees, counted with multiplicity.
The filtration by increasing central degree has its lower layer as
a subobject. All other layers have zero image, so the filtration
gives $\Psi L_v\simeq(\Psi L_u)[1]$. Put
\[
 f(Z)=\sum_k\kappa^k\dim H^k(Z),\qquad \kappa=2,\qquad
 a_x=f(\Psi U_x).
\]
The sum is finite, $f(Z[1])=\kappa^{-1}f(Z)$ and $a_x=0$ exactly
when $U_x\in\cC$. Thus the row corresponding to the given bundle is
\begin{equation}\label{tworow}
 \sum_{h(x)=u}m_x a_x-\kappa\sum_{h(x)=v}m_x a_x=0,
\end{equation}
where $m_x$ is the multiplicity in that bundle. We will use three
linear combinations of such rows. Each has just one nonzero
coefficient.

\begin{lemma}\label{test}
If $F'\in\cR$ and $\RH(F',J_i)=0$ for $0\le i\le14$, then $\RH(F',J_{15})=0$.
\end{lemma}
\begin{proof}
First take $\cC=\cB$. Use the rectangle as the only bundle
input and apply \textup{(R1)}--\textup{(R3)} to closure, with
$\cM=0$ and $A_{\mathrm{dual}}=\varnothing$. Now take
\[
 \Psi=\RH(F',\Pi(-)),\qquad \cC=\ker\Psi .
\]
This kernel contains all previously known bundles. By \eqref{back}
it also contains $J(0),\ldots,J(14)$. Include these as bundle
inputs, and from now on use only \textup{(R1)}, \textup{(R2)}
and the three combinations below. In particular, no twist is
inferred for this new kernel.

Write $v(t)=v+t\theta$ for a digit string $v$. In the table,
$(x,b)$ stands for $U_x\otimes V_b^G$. The columns headed $u$ and
$u+1$ list all remaining weights in each tensor product after removing
known constituents. Every displayed weight occurs once. Close under
\textup{(R1)} and \textup{(R2)} before the first group of rows and
after each group. The row numbers name the left sides of
\eqref{tworow}.
\[
\begin{array}{c|c|c|l|l}
 & (x,b) & u & \text{degree }u & \text{degree }u+1 \\\hline
 1&(177(12),7)&32&1377(10),477(10)&11777(10),3777(10)\\
 2&(377(11),8)&32&1377(10),477(10)&3777(10)\\\hline
 3&(277(10),1)&29&2677(8)&2277(9)\\
 4&(12(12),2)&29&1227(9)&226(10)\\
 5&(227(10),8)&29&1227(9)&2277(9),226(10)\\\hline
 6&(15(10),7)&27&135(8),1126(8),45(8),236(8)&1157(8),357(8),1267(8)\\
 7&(35(9),8)&27&135(8),45(8),236(8)&357(8)\\
 8&(26(10),88)&27&1126(8)&1267(8)
\end{array}
\]
Writing $\Lambda_j$ for the $j$-th row, the three cancellations are
\[
 \begin{aligned}
 \Lambda_2-\Lambda_1 &= 2a_{11777(10)},\\
 \Lambda_3+\Lambda_4-\Lambda_5 &= a_{2677(8)},\\
 \Lambda_7+\Lambda_8-\Lambda_6 &= 2a_{1157(8)} .
 \end{aligned}
\]
Each left hand side is zero, so the corresponding weight becomes
known before the next closure. At the end all $21$ weights
$bF+(c+15)\theta$, $b,c\ge0$, $b+c\le5$, are known.
Filtering $J(15)$ by its central degrees gives $\Psi J(15)=0$,
which proves the assertion.
\end{proof}

\begin{proposition}\label{period}
We have $J_{i+15}\simeq J_i[29]$ and $SJ_i\simeq J_{i+1}[-1]$ for all $i$.
\end{proposition}
\begin{proof}
Set $H_d^l=\Hom(J_d,J_0[l])$. By \eqref{back} and Proposition~\ref{ext}, $H_{14}^{28}$ has dimension one. By $\tau^{29}=S^{-1}[57]$ the same holds for $H_{15}^{29}$. Choose a nonzero map $u:J_{15}\to J_0[29]$. Apply $\Hom(-,J_{-d}[l])$ for $0\le d\le14$. The induced map is
\[
 H_d^{l-29}\longrightarrow (H_{14-d}^{57-l})^* .
\]
For $d=0$ this is an isomorphism by construction, and for $d=14$ by Serre duality. For $d=5,9$ the composition paired against $u$ is the product of the two successive arrows of index drops $d$ and $14-d$, transported by $\tau$. It is nonzero by Proposition~\ref{yoneda} and \eqref{back}, so again an isomorphism. All other pairs of spaces are zero.

Thus $F'=\tau^{14}\operatorname{Cone}(u)$ has no maps of any degree to $J_0,\ldots,J_{14}$. Apply Lemma~\ref{test} first to $F'$ and then to $\tau^{-1}F'$ and successive translates. This gives vanishing through $J_{29}$. Since $F'$ is the cone of a map from $J_{29}$ to $J_{14}[29]$, its identity is zero. Translation proves the first formula, and $S=\tau^{-29}[57]$ gives the second.
\end{proof}

\subsection{The graded arrows}
By Proposition~\ref{ext}, \eqref{back} and Proposition~\ref{period},
the graded morphisms among $J_0,\ldots,J_{14}$ have the following
basis. For an arrow $x$ from $i$ to $j$, using these representatives,
its ordinary cohomological degree $|x|$ satisfies
\begin{equation}\label{weights}
 |x|+29(j-i)/15=1-w(x)/15,\qquad
 \begin{array}{c|rrrr}
 x&1&\mathsf a&\mathsf b&\mathsf c\\\hline
 j-i\bmod15&0&10&6&1\\
 w(x)&15&10&6&1
 \end{array}
\end{equation}
where $1$ denotes the identity. Each arrow space has dimension one.
The only nonzero binary compositions of nonidentity arrows are
$\mathsf a\mathsf b$ and $\mathsf b\mathsf a$ in path order. Both are
nonzero multiples of $\mathsf c$ by Serre duality. The correction
on the left telescopes along paths. Signs always refer to ordinary
degrees.

\subsection{Twists using the dual block}\label{dualtwists}
We now prove \textup{(R3)} and \textup{(R4)} for the category
$\cC=\Pi^{-1}\cM$ with $\tau\cM=\cM$. We write $B_i^\vee$ for
the $i$-th member of the right dual exceptional collection.
For this indexed block the superscript denotes a categorical dual.
It is the right mutation of $B_i$ through the succeeding entries,
normalized by the triangle
\[
 B_i^\vee\longrightarrow B_i\longrightarrow K_{>i},
 \qquad K_{>i}\in\langle B_{i+1},\ldots,B_7\rangle ,
\]
with $B_i^\vee$ left orthogonal to the indicated span. Thus
$\RH(B_i^\vee,B_j)$ is $\kk$ if $i=j$ and zero otherwise. The
dual collection $B_7^\vee,\ldots,B_0^\vee$ generates $\cB_0$.
Applying $\RH(-,B_i)$ to its filtration of any $K\in\cB_0$ shows
that the factors are $\RH(K,B_i)^*\otimes B_i^\vee$.

For any $U$ the left adjoint of the inclusion of $\cB_0$ gives a
triangle
\[
 U'\longrightarrow U\longrightarrow K,\qquad
 U'\in{}^\perp\cB_0,\quad K\in\cB_0.
\]
Here $\RH(K,B_i)=\RH(U,B_i)$. Since $K\in\cC$, \eqref{rotation}
shows that $U\in\cC$ if and only if $U'(-1)\in\cC$. Twisting the
triangle by $-1$ shows that any two of
\[
 U\in\cC,\qquad U(-1)\in\cC,\qquad K(-1)\in\cC
\]
imply the third.

We maintain the condition $B_i^\vee(-1)\in\cC$ for every recorded
$i\in A_{\mathrm{dual}}$. Take $U=U_x$. When
$I(x)\subseteq A_{\mathrm{dual}}$, all factors of $K(-1)$ are in
$\cC$, proving \textup{(R3)}. When both members of the adjacent pair
are known, $K(-1)\in\cC$. In the situation of \textup{(R4)}, remove
all factors of $K(-1)$ except the one indexed by $i$. This remaining
factor contains a shift of $B_i^\vee(-1)$ as a direct summand,
because $\RH(U_x,B_i)\ne0$. This proves \textup{(R4)}.

\begin{proposition}\label{fifteen}
The fifteen objects $J_0,\ldots,J_{14}$ generate $\cR$.
\end{proposition}
\begin{proof}
Set $\cM=\langle J_0,\ldots,J_{14}\rangle$. By
Proposition~\ref{period} this subcategory is $\tau$-stable.
Thus $\cC=\Pi^{-1}\cM$ contains the rectangle and $J(t)$ for
$0\le t\le28$ by \eqref{back}. Starting with the empty set of
known weights, use these bundle inputs and the four rules of
\S\ref{weightops}. In particular the bundle and tensor operations
use only one central degree of unknowns. Apply \textup{(R4)}
to the following six rows in order, each time after both
$x$ and $x-\theta$ have been obtained by
\textup{(R1)}--\textup{(R3)}. As above, $v(t)=v+t\theta$.
\[
\begin{array}{c|l|l|l|r}
 i&x&I(x)&y&k\\\hline
 5&777777(7)&5&7777(-4)&28\\
 7&677777(3)&7&22(-2)&23\\
 4&7777777(5)&4,5&777(-3)&28\\
 6&6777777(2)&6,7&5(-2)&25\\
 3&66677(1)&3,4,5,6,7&77(-2)&18\\
 2&22222(7)&2,4,5,6,7&2(-1)&28
\end{array}
\]
For each row, in $B_i$ there is exactly one regular contribution, of multiplicity one, from the indicated $y$. The corresponding $z$ in succession is
\[
\begin{gathered}
 10\omega_7-29\theta,\quad 2\omega_2+\omega_6+5\omega_7-24\theta,\quad
 10\omega_7-29\theta,\\
 \omega_4+7\omega_7-26\theta,\quad 5\omega_6-19\theta,\quad 6\omega_2-23\theta .
\end{gathered}
\]
Reading the digits from left to right gives the simple reflections
carrying $z+\rho$ to $\rho$ in $k$ steps. Each digit in this table
denotes a reflection.
\[
\begin{array}{c|l}
i&\text{reflection indices}\\ \hline
5,4 &8765423143542654317654234567\\
7   &87654231435426543176542\\
6   &8765423143542654317654234\\
3   &876542314354265431\\
2   &8765423143542654376542876543
\end{array}
\]
Consequently $\RH(U_x,B_i)=\kk[-k]$ as no differential is possible with a single term. For example the first row isolates $B_5^\vee[28]$ as the entire projection $K$. Once the adjacent pair for that row is known, $B_5^\vee(-1)$ belongs to $\cC$. In the row indexed by $4$ the possible term from $5$ can therefore be discarded whatever its cohomological multiplicities. At each subsequent row $I(x)\setminus\{i\}$ consists entirely of earlier indices.

All six adjacent pairs are reached, and the resulting iteration of
\textup{(R1)}--\textup{(R3)} contains all $240$ weights of
$\mathcal G_8(1449/100,14)$, enumerated by the root orbit of
$\omega_8$. Lemma~\ref{anchors} implies $\cC=\cD(X)$.
The restriction of $\Pi$ to $\cR$ is the identity. Hence $\cR=\cM$.
\end{proof}

\section{From fifteen objects to eight}
The eight candidates in type $E_8$ have the correct numerical rank. To prove generation we need the higher multiplications on the three-cycles and five-cycles of \eqref{weights}. We derive their nonvanishing from a uniform bound on compositions.

\begin{lemma}\label{limit}
Put $G_*=\bigoplus_{i=0}^{14}J_i$. There is an integer $L_0$ such that any composite of $L_0$ morphisms in $\cR$ which individually induce the zero map on $\Hom^\bullet(G_*,-)$ is zero.
\end{lemma}
\begin{proof}
Call such a morphism a ghost. The bound for composites starting at $G_*$ is one. A common bound passes to shifts, finite sums and summands. In a triangle $U\to V\to W$, bounds $l,m$ for $U,W$ give $l+m$ for $V$. Indeed the first $l$ ghosts have composite factoring through $W$, and the next $m$ kill it. By Proposition~\ref{fifteen} each object has a bound.

For uniformity resolve the diagonal on $X\times X$ by finite sums of negative powers of $\OO(1)\boxtimes\OO(1)$ and truncate:
\[
 0\to K_N\to F_{N-1}\to\cdots\to F_0\to\OO_\Delta\to0,
 \qquad N>2\dim X .
\]
The extension class lies in $\Ext^N(\OO_\Delta,K_N)$, which is zero by Serre duality since its dual has negative degree. Thus the connecting morphism $\OO_\Delta\to K_N[N]$ vanishes. The complex of the $F_i$ ending in degree zero is $\OO_\Delta\oplus K_N[N-1]$ in the derived category. Use this complex as kernel from the first factor to the second and then apply $\Pi$. On $U\in\cR$ the result has $U$ as summand. Each external product contributes $R\Gamma(X,U(-t))\otimes\Pi\OO(-t)$, which is a sum of shifts of a fixed object. There are only finitely many $t$. Multiplying the maximum of their bounds by $N$ gives a uniform $L_0$.
\end{proof}

Use a strictly unital minimal $A_\infty$ model for the full differential graded subcategory of the fifteen objects. Such a model is obtained by contracting the morphism complexes onto cohomology, retaining the identities. Twisted complexes over this model give the triangulated envelope, fully faithfully in $\cR$ \cite[\S\S3,7]{Keller}. We use operations $m_l$ of degree $2-l$. A twisted complex is a finite sum of shifted objects with a strictly triangular degree-one matrix $\delta$ satisfying $\sum_l m_l(\delta,\ldots,\delta)=0$. The morphism differential inserts source and target twisting matrices on the two sides of a morphism. Composition likewise inserts them around and between two morphisms.

\begin{lemma}\label{cycles}
Each cycle of three consecutive $\mathsf a$'s and each cycle of five consecutive $\mathsf b$'s in \eqref{weights} has nonzero higher product at every starting vertex.
\end{lemma}
\begin{proof}
The degree and telescoping correction in \eqref{weights} imply that a nonzero product requires
\begin{equation}\label{count}
 \sum w(\text{inputs})=15+w(\text{output}).
\end{equation}
Let $y=\mathsf a$ or $\mathsf b$, $w=w(y)$, and $l=30/w$, respectively three or five. Indeed for $m_d$ the corrected degree of its output is the sum of the corrected input degrees plus $2-d$, hence equals $2-\sum w(\text{inputs})/15$. In a pure word of $y$'s we must have $dw\in\{16,21,25,30\}$. For either $w=10$ or $w=6$, only $30$ is divisible by $w$. Thus only $m_l$ can be nonzero and it is a scalar identity. If it vanishes at one point of a cycle, it vanishes throughout that cycle. The Stasheff relation on $l+1$ letters leaves just the two terms multiplying the first or last $l$ letters and composing with the remaining arrow.

Suppose this happens. For $j\in\ZZ$ take $p_j=p_0+jw\bmod15$ on that cycle, represented between zero and fourteen. Let $y_j$ be the arrow from $p_j$ to $p_{j+1}$, and put $Z_j=J_{p_j}[s_j]$ with $s_0=0$ and $s_{j+1}=s_j+|y_j|-1$. These arrows between shifted terms have degree one. For an arbitrary integer $m\ge2$ form
\[
 \Xi_i=(Z_i\xrightarrow{y_i} Z_{i+1}\to\cdots\to Z_{i+m}).
\]
Only adjacent entries are used for the twisting matrix. The twisting equation holds since all pure products on this cycle vanish.

Define $u_i:\Xi_i\to \Xi_{i-1}$ by identity on the overlap $Z_i,\ldots,Z_{i+m-1}$ and zero elsewhere. These degree-zero morphisms are closed. Strict unitality leaves only the two binary terms of the differential, which cancel because the two twisting matrices agree on the overlap, with both composites zero across its ends. Equivalently, using suspended degree $|f|-1$ and $b_2(\bar g,\bar f)=(-1)^{|g|}\overline{gf}$, the equation is $\delta_{i-1}u_i=u_i\delta_i$. Composites of at most $m$ consecutive $u_i$ still act as the identity on the common overlap by strict unitality. No such identity entry can be a boundary. For a differential to produce it from an entry $x$ with $r'$ insertions of $y$, \eqref{count} requires $r'w+w(x)=30$. For either $w$ this forces $x=y$ and $r'=l-1$, which uses the vanishing cycle product.

Now filter $\Hom^\bullet(J_t,\Xi_i)$ by columns numbered $0,\ldots,m$, keeping columns of index at least $k$ in filtration $F^k$. The differential increases the column. Its first part is postcomposition by $y$. At each interior column it is exact. Over all source indices, the identity goes to $y$, the other arrow among $\mathsf a,\mathsf b$ goes to a nonzero multiple of $\mathsf c$, and $y,\mathsf c$ go to zero. The incoming image is exactly this kernel. For a fixed source the incoming arrows are determined by their types and their common target, so this exactness after summing over sources also holds separately at each source. Only the end columns survive the first differential of the finite spectral sequence. Higher differentials can remove further classes but cannot add interior graded pieces. Thus $F^1=F^m$ on cohomology. The map induced by $u_i$ increases column by one and kills the last column. It sends everything into $F^m$ and the next map kills this image. Hence $u_{i-1}u_i$ is a ghost. Taking $m=2L_0$ contradicts Lemma~\ref{limit} and the surviving identity entry.
\end{proof}

\begin{corollary}\label{eight}
In type $E_8$ the terms $J_i$ with $i=0,1,2,3,4,6,7,8$ generate $\cR$.
\end{corollary}
\begin{proof}
Any vertex of a pure $l$-cycle belongs to the thick span of the others. The total ordinary degree of the arrows is $l-2$ by \eqref{weights}. Keeping the given vertex fixed, shift the others so that the internal arrows have degree one and the first and last arrows degree zero. The other vertices form a twisted complex, and the endpoint arrows give closed maps to and from that complex, since shorter products vanish. Their composite is the full product up to sign, a nonzero scalar identity by Lemma~\ref{cycles}. This gives a split summand. The cycles used for the seven missing indices are listed below in cyclic order, starting at the index to be added.
\[
\begin{gathered}
 (11,6,1),\quad(12,7,2),\quad(13,8,3),\\
 (9,0,6,12,3),\qquad (10,1,7,13,4),\\
 (5,0,10),\qquad(14,9,4).
\end{gathered}
\]
Every other term in a row is either one of the eight given terms or has been added in a previous row. Proposition~\ref{fifteen} now gives the assertion.
\end{proof}

\section{Identification of the residual categories}
\begin{proof}[Proof of Theorem~\ref{main}]
It remains to identify the endomorphism algebras of suitable generators. For $n=6$ use $J_i=J_i^+$. Write $(i,s)$ for $J_i[s]$ and take the ordered lists
\[
\begin{array}{c|l}
6&(0,0),(4,-7),(1,-1),(5,-8),(2,-2),(6,-9)\\
7&(5i,-9i),\qquad 0\le i\le6\\
8&(0,0),(6,-11),(1,-1),(7,-12),(2,-2),(8,-13),(3,-3),(4,-4).
\end{array}
\]
They generate by Proposition~\ref{small} and Corollary~\ref{eight}. To calculate graded Hom, translate both indices by the same amount and use the periods
\[
 J_{i+d}\simeq J_i[e],\qquad(d,e)=(12,22),(9,17),(15,29),
\]
respectively. In all three cases $SJ_i\simeq J_{i+1}[-1]$. For instance in $E_7$ one step in the list gives a source minus target difference of $-5$, replaced by $4$ using the period. The change of shift is $17-9=8$, just the degree in Proposition~\ref{ext}.

Explicitly, for unshifted source $J_i$ and target $J_j$ the residues of $j-i$ giving maps are
\[
\begin{array}{c|l}
6&0,1,4,9\\
7&0,1,5\\
8&0,1,6,10 .
\end{array}
\]
This follows from \eqref{back} and the same period reduction, using the sign interchange after six steps in type $E_6$. With the indicated shifts all lists are strong exceptional collections. Apart from identities there is one map for each step of length one or two to the right, except for the length-two step from position six to eight in type $E_8$. Every nonzero length-two space has target the Serre image of its source. The composition of the two adjacent arrows is therefore nonzero by Serre duality. All length-three paths vanish. This determines the endomorphism algebra, with the usual common choice of path order.

To compare with the quiver of the theorem, let $\mathsf S$ be its derived Serre functor and $P_*$ the simple projective at the sink $n$. The Euler matrix $E$ in the basis of simples is the identity minus the directed adjacency matrix. Thus $\mathsf S$ acts on dimension vectors by $E^{-1}E^{\mathsf t}$. An indecomposable in this hereditary category is a shifted module. Each application to a module changes the shift by zero or one, since a projective resolution of length one is taken to a complex of injectives. The sign of the next vector determines which occurs.

For convenience the table records the multiplication of the sink coordinate vector by successive powers of $E^{-1}E^{\mathsf t}$. Only the powers with nonzero sink coordinate are shown. Each absolute sink coordinate is one, and the last absolute vector is the starting vector.
\[
\begin{array}{c|l|l}
 n&i&\text{shift of }\mathsf S^i P_*\\\hline
 6&0,1,4,9,12&0,0,3,7,10\\
 7&0,1,5,9&0,0,4,8\\
 8&0,1,6,10,15&0,0,5,9,14
\end{array}
\]
Replace $J_i$ throughout by $\mathsf S^iP_*[i]$. This gives the same periods. Translating to $P_*$ as source and reading the sink coordinate gives exactly the same graded Hom spaces. The Serre pairings give the same compositions. For fullness on the quiver side the numerical argument does suffice. The Euler matrix of the listed exceptional objects is unitriangular, so their classes span the rational Grothendieck group of rank $n$. A nonzero object in their right orthogonal would have a nonzero indecomposable summand there. This summand is a shifted module, whose class is, up to sign, its nonzero dimension vector. The Euler form is nondegenerate since $E$ is unitriangular in a topological order. This gives a contradiction. Admissibility then gives fullness.

On each side the sum of the strong generators is a tilting object. Its derived endomorphism algebra has cohomology only in degree zero, so truncation identifies it up to quasi-isomorphism with its ordinary endomorphism algebra. The preceding path calculation identifies the two ordinary algebras, rescaling the basis of each nonzero length-two space to be the composite of its two arrows. The derived Hom functor for either tilting object is fully faithful on its thick span, by exactness and the assertion on the generator itself. Its essential image consists of the perfect complexes over this common algebra. This proves the equivalence.
\end{proof}

\section{Computations}\label{computations}
All calculations use integer arithmetic and rational elimination.
The root data are determined by the diagram specified at the
start of \S\ref{bundles}. In fundamental
coordinates the simple root $\alpha_i$ has a $2$ at $i$, a $-1$
at each neighbor and zeros elsewhere. The coordinates of
$\theta$ in the basis of simple roots, used to evaluate $h$, are
\[
 (1,2,2,3,2,1),\quad(2,2,3,4,3,2,1),\quad
 (2,3,4,6,5,4,3,2).
\]
The module calculations use the coefficients in \S\ref{norm} and
Appendix~\ref{arrows}. All weight tests use integral coordinates.
For a weight $x$ and a rational number $a/b$ the floor in
Lemma~\ref{anchors} is taken by Euclidean division, including at
negative coordinates.

\subsection{Parabolic relations and ranks}\label{ranks}
For Lemma~\ref{relations}, the common kernel defining each indicated
arrow has dimension one. We sum the contributions of length-two
paths separately for each ordered pair of constituents. No nonzero
sum remains. In small ranks the dimensions
of the modules used in the calculation, in the order of the block
followed by the additional bundles, are
\[
\begin{array}{c|rrrrrrrr}
 E_6&1&22&6&6&21&21&56&56\\
 E_7&1&12&77&352&34&296&529&1287 .
\end{array}
\]

Each test for Proposition~\ref{ext} fixes an ordered pair of bundles
and a twist. We decompose \eqref{bgg} into multiplicity complexes
indexed by $\lambda$ and count the nonempty ones. Their total
dimension is $D_{\rm tot}$ and their total cohomology dimension
is $c$. Both count only multiplicities. Here $m$ counts pairs of
consecutive nonempty degrees and $r_{\rm tot}$ sums all differential ranks.
\[
\begin{array}{c|rr|rrrr}
 &\text{tests}&\text{complexes}&D_{\rm tot}&m&r_{\rm tot}&c\\\hline
 E_6&359&20&32&8&9&14\\
 E_7&548&56&204&71&97&10\\
 E_8&1179&1217&28036&2661&14012&12
\end{array}
\]
The identity $D_{\rm tot}=2r_{\rm tot}+c$ provides a check on the sums.
Cohomology is computed in every degree of every complex.
The only surviving highest weight is zero. At twist zero there
is one class per diagonal entry. The other classes occur at the
twists and degrees in Proposition~\ref{ext}.

In types $E_6,E_7$ each pair of consecutive nonempty degrees has
one highest weight on each side. The number of distinct lowering
polynomials is $5,19$, respectively, with maximal word lengths
$2,4$. For these short words one can implement the raising test
by forming the contravariant Gram matrix on lowering words. Move
one leading $f_i$ across the form as $e_i$, commute it to the
right, and give the highest vector norm one. Dividing out the
radical gives the same weight space as the basis construction
in Appendix~\ref{normalization}. Testing the image against all
words of the appropriate weight detects the kernel of each
Levi raising operator. For example, in type $E_6$ the trivial
multiplicities for $C_1,C_1$ at $t=0$ have dimensions $3,2$ in
degrees $0,1$ and the differential has rank two.

In type $E_8$ the following table separates pairs involving the
larger modules. The second row includes both orders. The column
$e$ counts edges in the graphs of covers.
\[
\begin{array}{l|rr|rrrr}
\text{pair}&\text{tests}&\text{complexes}&D_{\rm tot}&m&e&r_{\rm tot}\\\hline
\text{other pairs}&1047&866&18428&1779&1798&9211\\
N\text{ and }C_4\text{ or }C_5&58&158&3670&444&444&1835\\
N,N&15&34&2951&124&139&1475\\
C_4,C_4&15&33&547&66&66&273\\
C_4,C_5&14&33&576&66&66&288\\
C_5,C_4&15&33&576&66&66&288\\
C_5,C_5&15&60&1288&116&116&642
\end{array}
\]
We checked the $2695$ edges in a separate pass over all $2661$
graphs. For every candidate pair $x,y$ we divided $x-y$ by the
greatest common divisor of its coordinates and tested membership
in the full set of $120$ positive roots. This agrees with the
test using the degree-one root layer, since no candidate pair
differs by a multiple of $\theta$. Inserting every edge in turn
never joined two vertices already connected.

For the last four rows, $(E,E')\in\{C_4,C_5\}^2$, each pair of
constituents contributes with multiplicity at most one at a fixed
weight. The arrow paths in the differential expansion of
Proposition~\ref{ext} determine the possible nonzero entries. If a
row or column has just one possible entry, we evaluate it. A nonzero
entry gives a pivot, so we remove its row and column. If it vanishes,
we erase only the entry. For the trivial self-pairing in degree zero
we use ordinary elimination.

The resulting rank lower bounds are exact. The sums of consecutive
bounds exhaust the dimension of each term except for the isolated
classes and the scalar identity in degree zero. For the pair
$C_5(5),C_5$ the trivial multiplicities have dimensions $1,2,1,1$
in degrees $0,1,2,10$. The ranks out of degrees $0,1$ are both one.

In type $E_8$ one can replace $(E,E')$ by $((E')^\vee,E^\vee)$ by transposing the Hom space. Ignoring the center for the moment, the Levi has type $E_7$. Let $\mathsf W$ be its minuscule representation of highest weight $\omega_7$. In its weight basis choose the nonzero simple raising and lowering coefficients to be one. This convention satisfies the Chevalley relations since every simple root string has length at most one and disjoint moves commute. For a normalized arrow $A_{xy}$ write $A_{xy,\beta}$ for the $\beta$ component of the intertwiner
$\mathsf W\to\Hom(U_x,U_y)$ extending its highest vector. At $\beta=x-y$ define
\[
       A_{xy,\beta}\ell_x=c_{xy}\ell_y.
\]
The minuscule tensor rule gives this weight, and $c_{xy}$ is obtained by lowering $A_{xy}\ell_x$ from $\omega_7$ to $\beta$ along any path in $\mathsf W$. All lowering operators annihilate $\ell_x$, so no commutator terms remain on the right. Nonvanishing is checked by the indicated lowering calculation for each arrow.

Choose a representative $w$ of the longest Weyl element which conjugates $e_i$ to $-f_i$, and invariant bilinear forms with $(\ell_x,w\ell_x)=1$. On $\mathsf W$ the map $w^{-1}$ takes the $\beta$ vector to the $-\beta$ vector times $\epsilon(-1)^{\operatorname{ht}(\omega_7-\beta)}$, with $\epsilon$ independent of $\beta$ and $\operatorname{ht}$ the simple-root height. This follows by lowering from the highest vector. The transpose is proportional to the reverse intertwiner by multiplicity one. Pairing its $\beta$ component on $\ell_x,w\ell_y$ gives the proportionality factor
\[
      \epsilon^{-1}(-1)^{\operatorname{ht}(\omega_7-\beta)}
      \frac{c_{xy}}{c_{yx}} .
\]
The minus sign of the dual Lie algebra action and the common scalar $\epsilon^{-1}$ can be suppressed by rescaling constituents geometrically according to central degree, since every arrow lowers that degree by one. This describes the same rank calculation using dual bundles. The central weights themselves must be negated.

\subsection{Generation and periodicity}
The rules of Proposition~\ref{small} reach all $72$ targets in type
$E_6$ and all $126$ in type $E_7$. In the $E_6$ calculation the last
adjacent twist supplies $444$. In type $E_8$ the four rules of
\S\ref{weightops} reach all $240$ targets of Proposition~\ref{fifteen}
without two-degree elimination. In the separate period calculation
of Lemma~\ref{test}, before the first cancellation the only missing constituent
of $J(15)$ has weight $5F+15\theta=77777(10)$. It enters the closure
under \textup{(R1)} and \textup{(R2)} after the third cancellation,
completing the list of $21$ constituents. For fixed inputs and a
fixed subset of \textup{(R1)}--\textup{(R4)}, the closure is independent
of the order of application, since every consequence remains valid
as the sets of known weights and dual indices grow.

\par\smallskip\noindent\emph{Type $E_8$, products.} The three constituent tests of
Proposition~\ref{yoneda} locate a unique contribution of degree
$2t$ in each case, at the pair $(U_{5F},U_{5F})$.
In the stated lexicographic order the ten maximal weights of
$\mathsf U$ have indices $9,13,14,15,20,21,23,24,25,26$.
Deleting index $25$ deletes $\gamma$. The sums and the
closure of the two subsets under raising are checked by the
simple reflections. These weight tests supply the vectors for
the pairing argument in the proof.

\raggedbottom
\appendix
\section{Bases and normalization of the arrows}\label{normalization}
In every elimination use the first nonzero coordinate as pivot. Subtract normalized previous rows as long as the leading position is occupied, then normalize the new row to leading coefficient one. In a nullspace take the successive free coordinates to be the standard unit vectors and solve backwards. In particular a one-dimensional kernel has a specified generator.

For $E_6$ any nonzero normalization works, since the two arrows of $C_1$ form a chain. For $E_7$ start each irreducible Levi module at its highest vector. Visit basis vectors in order of insertion, trying $f_i$ in increasing order of the Levi indices $i$ at each vector. Store a candidate $f_iv$ by its list of images
\[
 e_l f_i v=f_i e_l v+\delta_{li}\operatorname{wt}(v)_i v ,
\]
ordered by $(l,\text{basis index})$, where the subscript on the weight denotes the fundamental weight coordinate. Reduce this list as above. A new nonzero normalized remainder becomes the next basis vector. This works since the joint raising map is injective away from the highest weight. For an arrow take the matrix entries of weight $D$, ordered by (output, input), and impose $e_iR=Re_i$ for each Levi index.

For $E_8$ use a lowest vector $\ell_x$ in each Levi module. Omit the center while computing within the semisimple group $E_7$, whose longest element acts by $-1$. At each weight try $e_iv$ in order of $(i,\text{index at the preceding weight})$, starting indices afresh in each weight space. Use as coordinates
\[
 f_l e_i v=e_i f_l v-\delta_{li}\operatorname{wt}(v)_i v .
\]
Impose \eqref{lowest} in this basis. The stored expressions in raising
operators recover all values of the map from the value on $\ell_x$.
Only individual weight spaces are needed, starting from $\ell_y$.
Discard a weight $\eta$ if its difference from the lowest weight is
not a nonnegative integral sum of simple roots, or if its dominant
Weyl translate is not dominated by $y$. For any remaining weight,
construct the preceding weight spaces used in the raising recursion.
\section{The two remaining radical actions}\label{arrows}
The tables give the complete matrices of arrows in the multiplicity spaces of $M,N$. A triple $(i,j,c)$ means that the arrow from constituent $i$ to constituent $j$ has coefficient $c$ in the normalization of Appendix~\ref{normalization}. Indices start at zero after sorting. All unlisted entries are zero.

\subsection*{Arrows of \texorpdfstring{$M$}{M}}
{\footnotesize\setlength{\arraycolsep}{2pt}
\[\begin{array}{llll}
(0,2,1) & (0,4,1) & (0,7,1) & (1,5,1) \\
(1,8,1) & (1,9,1) & (19,27,1) & (21,27,1) \\
(24,27,1) & (22,28,1) & (25,28,1) & (26,28,1) \\
(3,10,1) & (8,10,23527/2832) & (5,10,-23527/5664) & (10,20,-17011168/36349215) \\
(10,21,1) & (10,19,1/2) & (10,23,1) & (4,11,1) \\
(2,11,1/2) & (8,11,493397/54693) & (5,11,-493397/109386) & (11,20,1) \\
(11,21,103/2280) & (11,19,309/224) & (11,23,1021/3990) & (11,24,2987/2280) \\
(11,25,2987/4560) & (11,22,-2987/9120) & (6,12,1) & (8,12,-77/15) \\
(5,12,77/30) & (12,20,1) & (12,21,64/399) & (12,19,2535/784) \\
(12,23,-52867/258324) & (12,24,4859/1596) & (12,25,5923/3192) & (12,22,-5923/6384) \\
(2,13,29/28) & (7,13,1) & (8,13,-752375/109386) & (5,13,752375/218772) \\
(13,21,2987/2280) & (13,23,5527/3192) & (13,24,-721/1140) & (13,25,-721/2280) \\
(13,22,721/4560) & (6,14,1) & (5,14,77/30) & (9,14,4/3) \\
(14,23,3019/63448) & (14,24,1) & (14,21,-1/2) & (14,25,1) \\
(14,22,39/32) & (14,26,115/308) & (7,15,1) & (4,15,-1/2) \\
(5,15,473/618) & (9,15,860/2163) & (15,23,1) & (15,24,-103/140) \\
(15,21,103/280) & (15,25,-103/280) & (15,22,-927/1120) & (15,26,-103/308) \\
(8,16,1) & (5,16,-15/16) & (9,16,-115/154) & (16,23,1) \\
(16,24,22/35) & (16,21,-11/35) & (16,25,11/35) & (16,22,209/105) \\
(16,26,20/21) & (6,17,1) & (7,17,1) & (4,17,103/230) \\
(9,17,1) & (8,17,-88/103) & (5,17,-176/345) & (17,23,1) \\
(17,24,1) & (17,21,1) & (17,26,1) & (17,25,1/2) \\
(17,22,2/3) & (9,18,1) & (8,18,-99/20) & (18,26,4/9) \\
(18,25,1/3) \\
\end{array}\]}

\subsection*{Arrows of \texorpdfstring{$N$}{N}}
{\footnotesize\setlength{\arraycolsep}{2pt}
\[\begin{array}{llll}
(0,3,1) & (1,3,1) & (1,4,1) & (1,5,1) \\
(2,5,1) & (2,6,1) & (15,19,1) & (15,20,1) \\
(16,20,1) & (17,20,1) & (17,21,1) & (18,21,1) \\
(3,7,1) & (7,15,-1150/741) & (4,8,1) & (3,8,-2/3) \\
(8,16,460/1911) & (8,17,-760/819) & (3,9,-23/133) & (5,9,1) \\
(9,16,-760/819) & (9,15,1400/2223) & (9,17,-40/621) & (6,10,1) \\
(5,10,-8/13) & (4,10,-230/1001) & (10,18,-1/2) & (10,17,-20/39) \\
(10,16,40/273) & (5,11,1) & (3,11,-115/38) & (11,17,40/39) \\
(11,15,800/741) & (6,12,1) & (5,12,-10/13) & (12,18,1) \\
(12,17,-10/13) & (6,13,1) & (5,13,14/13) & (4,13,-46/195) \\
(13,18,-5/7) & (13,17,-10/13) & (13,16,-80/91) & (6,14,1) \\
(14,18,16/7) \\
\end{array}\]}

\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/06/README.md}{computational supplement on GitHub} gives the differential rank calculations, generation certificates and checks of the tables in Appendix~B.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, writing and testing the code for the computations, and drafting and revising the manuscript.\par
}

\end{document}